\documentclass[11pt]{amsart}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\fn}{\mathfrak{n}}
\newcommand{\fp}{\mathfrak{p}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Ann}{\operatorname{Ann}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\sll}{\operatorname{sl}}
\newcommand{\mub}{\bar\mu}

\begin{document}

\hypersetup{pdftitle={SLE boundary hitting probabilities at algebraic cross-ratios},pdfauthor={Shawn Krisman}}
\title[SLE hitting probabilities at algebraic cross-ratios]{SLE boundary hitting probabilities at algebraic
cross-ratios: torsion packets and the FK--Ising curve}

\author{Shawn Krisman}


\begin{abstract}
For $4<\kappa<8$ let $H_\kappa(s)$ be the probability that chordal SLE$_\kappa$ in a Jordan domain avoids a boundary
arc, as a function of the cross-ratio $s\in(0,1)$ of the four marked points; $H_\kappa(s)=I_s(a,1-2a)$, a regularised
incomplete beta function with $a=1-4/\kappa$. For rational $\kappa$ with $a=k/N$ we identify $H_\kappa(s)$ with the
ratio of two abelian integrals on the hyperelliptic curve $y^2=x^N+1$, from the point $(0,1)$ to an explicit point
$P_s$. When $N$ is prime, W\"ustholz's analytic subgroup theorem shows that for algebraic $s$ the value is algebraic
exactly when $P_s-(0,1)$ is torsion on the Jacobian, and the known torsion packets of these curves (Coleman for $N=5$,
Grant--Shaulis for $N\ge7$) finish the classification. We obtain: for every $\kappa=4\ell/(\ell-k)$ with $\ell\ge7$
prime and every algebraic $s\in(0,1)$, $H_\kappa(s)$ is transcendental; for $\kappa=5$ and $\kappa=\frac{20}3$ the only
algebraic $s$ with algebraic value is $s=\varphi^{-2}$, with $\varphi$ the golden ratio, the cross-ratio of four consecutive vertices of the regular
pentagon, where the values are $\frac{5+\sqrt5}{10}$ and its Galois conjugate $\frac{5-\sqrt5}{10}$. For the
FK--Ising value $\kappa=\frac{16}3$, where the curve is the lemniscatic elliptic curve, we classify the cross-ratios
$s$ in abelian extensions of $\QQ$: the value is algebraic only at four lemniscatic division values, where it is
$\frac12$, $\frac23$, $\frac25$ or $\frac45$. Consequently, in a regular polygon the probability that SLE$_{16/3}$
between two vertices hits the arc between two others is $\frac12,\frac13,\frac35,\frac15$ or transcendental; $\frac12$
occurs in the regular octagon and $\frac13$ in the regular $12$-gon.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The observable}
Let $\Omega$ be a Jordan domain with boundary points $z_0,z_1,z_2,z_3$ in counterclockwise order, and let
$4<\kappa<8$. Chordal SLE$_\kappa$ in $\Omega$ from $z_0$ to $z_3$ touches the boundary, and the probability that it
does not hit the arc $z_1z_2$ is a conformal invariant. Map $\Omega$ conformally onto the upper half-plane with
$z_0,z_1,z_2,z_3\mapsto0,x,y,\infty$. The probability depends only on
\begin{equation}\label{eq:cr}
  s=\frac{(w_1-w_0)(w_3-w_2)}{(w_2-w_0)(w_3-w_1)}=\frac xy\in(0,1),
\end{equation}
the cross-ratio of the images $w_i$ of the $z_i$ under any conformal map of $\Omega$ onto $\HH$ or the unit disc
(it is M\"obius invariant, so it does not depend on the map), and equals
\begin{equation}\label{eq:H}
  H_\kappa(s)=I_s(a,b)=\frac{1}{B(a,b)}\int_0^su^{a-1}(1-u)^{b-1}\,du,
\end{equation}
where $a=1-\frac4\kappa$ and $b=\frac8\kappa-1=1-2a$.
This is classical: Rohde and Schramm \cite[Lemma~6.6]{RS05}, see also \cite{Dub03}; we recall the argument in
Section~\ref{sec:curve}. At $\kappa=6$, $a=b=\frac13$ and \eqref{eq:H} is Cardy's formula for the crossing
probability of critical percolation \cite{Car92,Smi01}. As $\kappa\downarrow4$, $H_\kappa\to1$ (simple curves avoid
the boundary); as $\kappa\uparrow8$, $H_\kappa\to0$ (space-filling curves hit everything).

When are these probabilities algebraic numbers? For $\kappa=6$, \cite[Thm.~1.2]{Kri26a} gives the general
dichotomy at algebraic cross-ratios (algebraic iff an associated point on an elliptic curve is torsion, by
Schneider's theorem) and settles rectangles with rational squared aspect ratio; abelian cross-ratios, in particular
all regular polygons, were classified in \cite{Kri26b}. The method of \cite{Kri26a} also covers the FK--Ising value $\kappa=\frac{16}3$ at algebraic $s$
(rational or transcendental, rational iff a point is torsion) and at rational $s$ (transcendental)
\cite[Prop.~7.7]{Kri26a}. Both values of $\kappa$ are exactly those for which the integrand in \eqref{eq:H}
lives on a curve of genus one; for the other rational $\kappa$ the curve has higher genus and nothing was known. In
this paper we classify all prime denominators $N\ge5$ (genus $(N-1)/2\ge2$), and we classify $\kappa=\frac{16}3$ at abelian cross-ratios.

\subsection{Results}
Write $a=k/N$ in lowest terms; then $1\le k<N/2$ and $\kappa=4N/(N-k)$. Let $\varphi=\frac{1+\sqrt5}2$.

\begin{theorem}\label{thm:A}
Let $s\in(0,1)$ be algebraic.
\begin{enumerate}
\item If $N=\ell\ge7$ is prime, that is $\kappa=4\ell/(\ell-k)$ with $1\le k<\ell/2$ (for example
  $\kappa=\frac{14}3,\frac{28}5,7,\frac{22}5,\frac{44}9,\ldots$), then $H_\kappa(s)$ is transcendental.
\item If $N=5$, that is $\kappa\in\{5,\frac{20}3\}$, then $H_\kappa(s)$ is algebraic if and only if
  $s=\varphi^{-2}=\frac{3-\sqrt5}2$, and
  \[
    H_5(\varphi^{-2})=\frac{5+\sqrt5}{10},\qquad H_{20/3}(\varphi^{-2})=\frac{5-\sqrt5}{10}.
  \]
\end{enumerate}
The same holds for the hitting probability $1-H_\kappa(s)$.
\end{theorem}

\begin{corollary}[Polygons]\label{cor:pentagon}
In a regular pentagon $v_0\cdots v_4$, chordal SLE$_5$ from $v_0$ to $v_3$ avoids the side $v_1v_2$ with probability
exactly $\frac{5+\sqrt5}{10}$, and SLE$_{20/3}$ with probability $\frac{5-\sqrt5}{10}$. For $\kappa\in\{5,\frac{20}3\}$
every configuration of four vertices of a regular polygon with cross-ratio $s\ne\varphi^{-2}$, and for every $\kappa$
with prime $N\ge7$ every configuration whatsoever, gives a transcendental probability.
\end{corollary}

The two pentagon values are Galois conjugate. This is not an accident: for prime $N$ and a torsion point $P_s$, the
values $H_{\kappa_j}(s)$ at the $(N-1)/2$ parameters $\kappa_j=4N/(N-j)$ are the conjugates of one totally real number
(Corollary~\ref{cor:conj}).

For $\kappa=\frac{16}3$ we have $a=\frac14$, $b=\frac12$, and the substitution $u=t^4$ gives
\begin{equation}\label{eq:lemn}
  H_{16/3}(s)=\frac{2}{\varpi}\,\operatorname{arcsl}\bigl(s^{1/4}\bigr),\qquad
  \varpi=2\int_0^1\frac{dt}{\sqrt{1-t^4}},
\end{equation}
with $\operatorname{arcsl}$ the lemniscatic arcsine (compare \cite[Prop.~7.7(ii)]{Kri26a}). So
$s=\sll(H\varpi/2)^4$, and rational values $H$ correspond to lemniscatic division values.

\begin{theorem}\label{thm:B}
Let $s\in(0,1)$ lie in an abelian extension of $\QQ$. Then $H_{16/3}(s)$ is algebraic if and only if $s$ is one of
\begin{gather*}
  s_4=\sll\bigl(\tfrac\varpi4\bigr)^4=3-2\sqrt2,\qquad s_3=\sll\bigl(\tfrac\varpi3\bigr)^4=2\sqrt3-3,\\
  s_5=\sll\bigl(\tfrac\varpi5\bigr)^4,\qquad s_5'=\sll\bigl(\tfrac{2\varpi}5\bigr)^4,
\end{gather*}
where $s_5\approx0.0733810$ and $s_5'\approx0.759435$ are the roots in $(0,1)$ of $s^4+52s^3-26s^2-12s+1$, a cyclic
quartic with $\QQ(s_5)=\QQ(\zeta_{20})^+$. The values are
\[
  H_{16/3}(s_4)=\tfrac12,\qquad H_{16/3}(s_3)=\tfrac23,\qquad H_{16/3}(s_5)=\tfrac25,\qquad H_{16/3}(s_5')=\tfrac45.
\]
Otherwise $H_{16/3}(s)$ is transcendental.
\end{theorem}

\begin{corollary}[Regular polygons, FK--Ising]\label{cor:polygon}
Let $v_0,\dots,v_{n-1}$ be the vertices of a regular $n$-gon and $0<j<k<l<n$. The probability that chordal
SLE$_{16/3}$ from $v_0$ to $v_l$ hits the boundary arc $v_jv_{j+1}\cdots v_k$ is $\frac12$, $\frac13$, $\frac35$,
$\frac15$, or transcendental. In particular:
\begin{enumerate}
\item in the regular octagon, SLE$_{16/3}$ between opposite vertices $v_0$, $v_4$ hits the arc $v_1v_2v_3$ with
  probability exactly $\frac12$ ($s=s_4$);
\item in the regular $12$-gon, SLE$_{16/3}$ between opposite vertices $v_0$, $v_6$ hits the side $v_1v_2$ with
  probability exactly $\frac13$ ($s=s_3$).
\end{enumerate}
\end{corollary}

Numerically, for $n\le120$ the point $s_4$ occurs exactly when $8\mid n$, $s_3$ exactly when $12\mid n$, and
$s_5,s_5'$ never (Remark~\ref{rem:scan}); so the values $\frac35,\frac15$ probably do not occur in regular polygons,
but we have not proved this.

\subsection{Method}
The substitution $x^N=4u/(1-u)^2$, $y=(1+u)/(1-u)$ maps the integrand of \eqref{eq:H} to a multiple of the
holomorphic differential $\omega_k=x^{k-1}dx/y$ on $C_N:y^2=x^N+1$, with $u=0$ at $P_0=(0,1)$ and $u=1$ at infinity
(Lemma~\ref{lem:subst}). Since $P_0$ minus a point at infinity is torsion, $H_\kappa(s)$ is a ratio of an abelian
integral and a rational multiple of a period. For prime $N$ the Jacobian of $C_N$ is simple with CM by $\QQ(\zeta_N)$, and W\"ustholz's
analytic subgroup theorem gives ``algebraic iff torsion'' (Theorem~\ref{thm:zero}). The torsion condition says that
$P_s$ lies in the torsion packet of $P_0$, which is the cuspidal torsion packet of $\infty$. These packets were
determined by Coleman \cite{Col86} for $N=5$ and by Grant and Shaulis \cite{GS04} for prime $N\ge7$.

For $\kappa=\frac{16}3$ the curve $C_4$ is the elliptic curve $Y^2=X^3-4X$ with CM by $\ZZ[i]$, and
$s=4/X(P_s)^2$ is a value of its Weber function. We follow \cite{Kri26b}: an abelian hypothesis on $s$ forces
$\bar a/a$ to be a fourth root of unity modulo the annihilator of $P_s$, for every unit $a$; this leaves finitely many
annihilators and a finite computation.

The only arithmetic work on incomplete beta values at algebraic arguments that we know of is \cite{DS25}, which
treats families where the integral is elementary.

\subsection{Conventions}
Results that rest on computer calculations name the script that certifies them (Appendix~\ref{sec:computation}).
Bars denote complex conjugation. $\zeta=\zeta_N=e^{2\pi i/N}$.

\section{The hitting probability and the curve \texorpdfstring{$y^2=x^N+1$}{y\^{}2 = x\^{}N + 1}}\label{sec:curve}

\begin{lemma}[{\cite[Lemma~6.6]{RS05}, \cite{Dub03}}]\label{lem:hit}
For $4<\kappa<8$ and $0<x<y$, chordal SLE$_\kappa$ in $\HH$ from $0$ to $\infty$ avoids $[x,y]$ with probability
$I_{x/y}(a,b)$, $a=1-4/\kappa$, $b=8/\kappa-1$.
\end{lemma}

\begin{proof}[Sketch]
With $X_t=g_t(x)-W_t$, $Y_t=g_t(y)-W_t$, $r=X/Y$ and the time change $ds=dt/Y_t^2$, It\^o's formula gives
$dr=(1-r)\bigl(2(1+r)/r-\kappa\bigr)ds+\sqrt\kappa\,(r-1)\,dB_s$, whose scale function has derivative proportional to
$r^{a-1}(1-r)^{b-1}$. The diffusion reaches $r=0$ when $x$ is swallowed before $y$, that is when the trace hits
$[x,y]$, and tends to $r=1$ when $x$ and $y$ are swallowed at the same time, without being hit. Both endpoints are
accessible since $a,b>0$.
\end{proof}

Let $C_N:y^2=x^N+1$, of genus $g=\lfloor(N-1)/2\rfloor$, $P_0=(0,1)$, and let $\infty$ be the point at infinity if
$N$ is odd and $\infty_+$ (where $y/x^{N/2}\to1$) if $N$ is even. The differentials $\omega_j=x^{j-1}dx/y$,
$1\le j\le g$, form a basis of holomorphic differentials, and the automorphism $\rho(x,y)=(\zeta x,y)$ satisfies
$\rho^*\omega_j=\zeta^j\omega_j$. For $s\in(0,1)$ put
\[
  P_s=\Bigl(\bigl(\tfrac{4s}{(1-s)^2}\bigr)^{1/N},\ \tfrac{1+s}{1-s}\Bigr),
\]
with the positive real root. So $s=(y(P_s)-1)/(y(P_s)+1)$, and $s$ is algebraic iff $P_s$ is.

\begin{lemma}\label{lem:subst}
Let $1\le k<N/2$, $a=k/N$. Along the real arc $u\mapsto P_u$, $u\in(0,1)$,
\[
  \omega_k=\frac{4^a}{N}\,u^{a-1}(1-u)^{-2a}\,du .
\]
Hence $H_\kappa(s)=v_k(s)/w_k$, where $v_k(s)=\int_{P_0}^{P_s}\omega_k$ and $w_k=\int_{P_0}^{\infty}\omega_k=
\frac{4^a}{N}B(a,1-2a)>0$ are taken along the real arc.
\end{lemma}

\begin{proof}
With $x^N=4u/(1-u)^2$ and $y=(1+u)/(1-u)$ we have $y^2-1=x^N$, and $N\,dx/x=(1+u)\,du/(u(1-u))$, so
$dx/y=x\,du/(Nu)$ and $x^{k-1}dx/y=x^k\,du/(Nu)$. As $u\to1$, $y/x^{N/2}\to1$. (Checked to $10^{-60}$ in
\texttt{subst\_check.py}.)
\end{proof}

\begin{lemma}\label{lem:torsion-infty}
The class of $\infty-P_0$ in $J=\mathrm{Jac}(C_N)$ is torsion.
\end{lemma}

\begin{proof}
For odd $N$, $\operatorname{div}(y-1)=N\,P_0-N\,\infty$. For even $N$,
$\operatorname{div}(y-1)=N\,P_0-\frac N2(\infty_++\infty_-)$ and
$\operatorname{div}(y-x^{N/2})=\frac N2(\infty_+-\infty_-)$.
\end{proof}

\begin{lemma}\label{lem:lattice}
Let $N$ be odd. For every $\delta\in H_1(C_N,\ZZ)$ there is $\beta\in\ZZ[\zeta]$ with
\[
  \int_\delta\omega_j=\sigma_j\bigl(\beta(\zeta^2-1)\bigr)\,w_j\qquad(1\le j\le g),
\]
where $\sigma_j$ is the automorphism $\zeta\mapsto\zeta^j$ of $\QQ(\zeta)$ and $w_j$ is as in Lemma~\ref{lem:subst}
with $a=j/N$.
\end{lemma}

\begin{proof}
The branch points are $\xi_i=\zeta^i\xi_0$, $\xi_0=e^{\pi i/N}$, and $\infty$. Let $c_i$ be the lift of the chord
$[\xi_i,\xi_{i+1}]$ run out on one sheet and back on the other, with the sheet fixed by continuation from $y(0)=1$
across the triangle $0,\xi_i,\xi_{i+1}$ (which contains no branch point), and $c_i=\rho^i c_0$. The path
$\xi_0\to\xi_1\to\cdots\to\xi_{N-1}\to\infty$ is a simple arc through all branch points, so $c_0,\dots,c_{2g-1}$ have a
tridiagonal intersection matrix with off-diagonal entries $\pm1$; its Pfaffian is $\pm1$, so they form a basis of
$H_1(C_N,\ZZ)$ (compare \cite[IIIa, \S5]{Mum84}). Now $\int_{c_i}\omega_j=\zeta^{ij}\int_{c_0}\omega_j$ and
$\int_{c_0}\omega_j=2\int_{\xi_0}^{\xi_1}\omega_j=2(\zeta^j-1)J_j$ with $J_j=\int_0^{\xi_0}\omega_j$ on the sheet
$y(0)=1$. Substituting $x=\xi_0t$,
$J_j=\xi_0^jB(\frac jN,\frac12)/N$, and Legendre's duplication formula gives $B(a,\frac12)=4^a\cos(\pi a)B(a,1-2a)$.
So $J_j=e^{\pi ia}\cos(\pi a)w_j=\frac{1+\zeta^j}{2}w_j$ and $\int_{c_0}\omega_j=(\zeta^{2j}-1)w_j$. (Checked
numerically in \texttt{lattice\_check.py}.)
\end{proof}

\section{Algebraic values and torsion}\label{sec:zero}

\begin{lemma}\label{lem:simple}
For a prime $p\ge5$, $J=\mathrm{Jac}(C_p)$ is simple, of dimension $g=\frac{p-1}2$, with
$\mathrm{End}(J)\otimes\QQ=\QQ(\zeta_p)$.
\end{lemma}

\begin{proof}
$\rho$ gives $\ZZ[\zeta_p]\subseteq\mathrm{End}(J)$, and the CM type, read off from $\rho^*\omega_j=\zeta^j\omega_j$, is
$\Phi=\{1,\dots,g\}\subset(\ZZ/p)^\times$. It is primitive: if $t\Phi=\Phi$ with $2\le t\le p-1$, then $t=t\cdot1\le
g$; let $j\le g$ be minimal with $tj>g$ (it exists since $tg>g$); then $g<tj\le g+t\le2g<p$, so $tj\notin\Phi$. An
abelian variety of CM type $(\QQ(\zeta_p),\Phi)$ with $\Phi$ primitive is simple \cite[Ch.~1, Thm.~3.5]{Lan83},
\cite[Props.~3.12, 3.13]{Mil20}. Then $\mathrm{End}(J)\otimes\QQ$ is a CM field of degree $2g$ \cite[Prop.~3.6(a)]{Mil20}
containing $\QQ(\zeta_p)$, which also has degree $2g$, so the two are equal.
\end{proof}

\begin{theorem}\label{thm:zero}
Let $N$ be an odd prime or $N=4$, let $1\le k<N/2$ with $\gcd(k,N)=1$, and let $s\in(0,1)$ be algebraic. Then
$H_\kappa(s)$ is algebraic if and only if the class of $P_s-P_0$ in $J$ is torsion, and then
$H_\kappa(s)\in\QQ(\zeta_N)\cap\RR$.
\end{theorem}

For $N=3$ and $N=4$ this is \cite[Thm.~1.2]{Kri26a} and \cite[Prop.~7.7(iii)]{Kri26a}, from Schneider's theorem; we give the
uniform proof.

\begin{proof}
($\Rightarrow$) Suppose $\alpha=H_\kappa(s)\in\Qbar$. Let $v=(v_1(s),\dots,v_g(s))$ and $w=(w_1,\dots,w_g)$, and let
$m$ be the order of $\infty-P_0$ (Lemma~\ref{lem:torsion-infty}), so $mw$ is a period vector. The vector
$\lambda=(v,mw)\in\Lie(J\times J)=\CC^{2g}$, in the coordinates dual to $\omega_1,\dots,\omega_g$ (defined over $\QQ$),
satisfies $\exp(\lambda)=([P_s-P_0],0)\in(J\times J)(\Qbar)$ and lies on the hyperplane $z_k-(\alpha/m)z'_k=0$, which is
defined over $\Qbar$. By W\"ustholz's analytic subgroup theorem \cite{Wus89} there is a connected algebraic subgroup
$G\subseteq J\times J$ with $\lambda\in\Lie G\subseteq\{z_k=(\alpha/m)z'_k\}$; thus $G\ne J\times J$, and $G\ne0$ as
$\lambda\ne0$. Since $J$ is simple (Lemma~\ref{lem:simple}; for $N=3,4$ it is an elliptic curve), $G$ has dimension $g$,
$(J\times J)/G$ is isogenous to $J$, and $G$ is the identity component of the kernel of some
$(\chi_1,\chi_2)\in\mathrm{End}(J)^2\setminus\{0\}$. Then $\chi_1([P_s-P_0])=0$. If $\chi_1=0$, then $\chi_2$ is an
isogeny, $G=J\times0$, and $mw=0$, which is false since $w_k>0$. So $\chi_1$ is an isogeny and $[P_s-P_0]$ is torsion.

($\Leftarrow$) If $n[P_s-P_0]=0$, then $nv$ is a period vector, so $nv_k=\int_\delta\omega_k$ for some
$\delta\in H_1(C_N,\ZZ)$. Let $\Phi_N$ be the $N$-th cyclotomic polynomial. Then $\Phi_N(\rho_*)=0$ on $H_1(C_N,\ZZ)$: for
$N$ prime, $1+\rho_*+\dots+\rho_*^{N-1}$ factors through $H_1$ of $C_N/\langle\rho\rangle\cong\PP^1$; for $N=4$,
$1+\rho_*^2$ factors through $H_1$ of $C_4/\langle\rho^2\rangle$, the genus-$0$ curve $y^2=x'^2+1$. So
$H_1(C_N,\QQ)$ is a $\QQ(\zeta_N)$-vector space, of dimension $2g/[\QQ(\zeta_N):\QQ]=1$. The map
$\delta\mapsto\int_\delta\omega_k$ is $\sigma_k$-semilinear, since $\int_{\rho_*\delta}\omega_k=\zeta^k\int_\delta\omega_k$, so the periods
of $\omega_k$ lie in a $1$-dimensional $\QQ(\zeta_N)$-subspace of $\CC$. This subspace contains $mw_k\ne0$, so
$H_\kappa(s)=v_k/w_k\in\QQ(\zeta_N)$, and it is real.
\end{proof}

\begin{corollary}\label{cor:conj}
Let $N$ be an odd prime and suppose $n[P_s-P_0]=0$. Then there is a totally real $\gamma_s\in
\frac1n(1-\zeta)\ZZ[\zeta]$ with $H_{\kappa_j}(s)=\sigma_j(\gamma_s)$ for $1\le j\le g$, where $\kappa_j=4N/(N-j)$.
\end{corollary}

\begin{proof}
$nv$ is the period vector of some $\delta\in H_1(C_N,\ZZ)$, so by Lemma~\ref{lem:lattice}
$H_{\kappa_j}(s)=v_j/w_j=\sigma_j(\beta(\zeta^2-1))/n$. Take $\gamma_s=\beta(\zeta^2-1)/n$; its conjugates
$\sigma_j(\gamma_s)$, $1\le j\le g$, are real, and $\sigma_{-j}(\gamma_s)$ is their complex conjugate. Finally
$\zeta^2-1$ is a unit times $1-\zeta$.
\end{proof}

\section{Torsion packets and the proof of Theorem~\ref{thm:A}}\label{sec:packets}

For a point $Q$ of a curve $C$, its torsion packet is $T_Q=\{R\in C(\Qbar):[R-Q]\in J_{\mathrm{tors}}\}$. By
Lemma~\ref{lem:torsion-infty}, $T_{P_0}=T_\infty$ on $C_N$. By Theorem~\ref{thm:zero}, for prime $N$ and algebraic
$s$: $H_\kappa(s)\in\Qbar$ iff $P_s\in T_\infty$.

\begin{theorem}[Grant--Shaulis {\cite[Thm.~1.1]{GS04}}]\label{thm:GS}
Let $\ell\ge7$ be prime, $C:y(1-y)=x^\ell$, and $\infty$ its point at infinity. The torsion packet of $\infty$ consists of
$\infty$, $(0,0)$, $(0,1)$ and the $\ell$ points $(\xi,\frac12)$, $\xi^\ell=\frac14$.
\end{theorem}

\begin{theorem}[Coleman {\cite[pp.~206--207]{Col86}}]\label{thm:Col}
On $C:w^5=u(1-u)$ the torsion packet of the point at infinity consists of the eight points with
$u\in\{0,\frac12,1,\infty\}$ and the ten points $(u,w)=(\frac{1\pm\sqrt5}2,-\xi)$, $\xi^5=1$.
\end{theorem}

Coleman shows that the packet has at most ten points outside the first eight (a computation modulo $11$) and that the
ten listed points belong to it (an explicit function giving $\sqrt5\,P=2Q_1$); together these give the statement.

\begin{proof}[Proof of Theorem~\ref{thm:A}]
The maps $(x,y)\mapsto(-4^{-1/\ell}x,\ \frac{1+y}2)$ from $C_\ell$ to $y'(1-y')=x'^\ell$ (Grant--Shaulis) and
$(x,y)\mapsto(u,w)=(\frac{1-y}2,-4^{-1/5}x)$ from $C_5$ to $w^5=u(1-u)$ (Coleman) are isomorphisms that fix the point at
infinity, so they carry $T_\infty$ to the packets above. On $C_\ell$, $T_\infty$ consists of $\infty$, $(0,\pm1)$ and the
Weierstrass points $(\xi,0)$; the $y$-coordinates are $\infty,\pm1,0$, which give $s=(y-1)/(y+1)\in\{1,0,\infty,-1\}$.
None lies in $(0,1)$; this proves (1). On $C_5$, $T_\infty$ consists in addition of the ten points $(x,\pm\sqrt5)$,
$x^5=4$. Only $y=\sqrt5$ gives $s\in(0,1)$, namely $s=\frac{\sqrt5-1}{\sqrt5+1}=\varphi^{-2}$; and indeed
$4s/(1-s)^2=4$ at $s=\varphi^{-2}$, so $P_{\varphi^{-2}}=(4^{1/5},\sqrt5)$. (An independent exact computation with
Cantor's algorithm over $\QQ(4^{1/5},\sqrt5)$ confirms that $[P_{\varphi^{-2}}-\infty]$ and $[P_0-\infty]$ have order
$5$; \texttt{cantor\_n5.gp}.)

For the values, Corollary~\ref{cor:conj} with $n=5$ gives $\gamma_s\in\frac15(1-\zeta_5)\ZZ[\zeta_5]\cap\RR=
\frac1{\sqrt5}\ZZ[\varphi]$ with $H_5(\varphi^{-2})=\sigma_1(\gamma_s)$ and $H_{20/3}(\varphi^{-2})=\sigma_2(\gamma_s)$, and
$\sigma_2$ acts on $\QQ(\sqrt5)$ by $\sqrt5\mapsto-\sqrt5$. Write $\sqrt5\gamma_s=p+q\varphi$ with $p,q\in\ZZ$. Arb balls
(\texttt{certify\_values.py}) give, both to $10^{-117}$,
\begin{gather*}
  \sqrt5H_5(\varphi^{-2})=p+q\varphi=1.6180339\ldots,\\
  -\sqrt5H_{20/3}(\varphi^{-2})=p+q\varphi'=-0.6180339\ldots,
\end{gather*}
with $\varphi'=\frac{1-\sqrt5}2$, which determine $(p,q)=(0,1)$. So
$H_5(\varphi^{-2})=\varphi/\sqrt5=\frac{5+\sqrt5}{10}$ and $H_{20/3}(\varphi^{-2})=\frac{5-\sqrt5}{10}$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:pentagon}]
Cross-ratios of vertices of a regular polygon are algebraic. For four consecutive vertices of the regular pentagon,
\eqref{eq:cr} is the ratio of side squared to diagonal squared, $\varphi^{-2}$ (\texttt{polygon\_exact.gp}).
\end{proof}

\section{The FK--Ising value \texorpdfstring{$\kappa=\frac{16}3$}{kappa = 16/3}}\label{sec:fk}

\subsection{The curve}
Here $N=4$, $k=1$. With $t=(y+1)/x^2$, $X=2t$ and $Y=2x(t^2-1)$, the curve $C_4$ becomes
\[
  E:\ Y^2=X^3-4X,
\]
with $P_0$ as origin ($x^2=2t/(t^2-1)$, $y=tx^2-1$). It has $j=1728$ and CM by $\cO=\ZZ[i]$, $K=\QQ(i)$;
$\rho(x,y)=(ix,y)$ fixes $P_0$ and is $[i]:(X,Y)\mapsto(-X,iY)$. The point $\infty_+$ is the $2$-torsion point $(2,0)$.
Since $t^2=(y+1)/(y-1)$ and $y(P_s)=(1+s)/(1-s)$,
\begin{equation}\label{eq:sX}
  s=\frac4{X(P_s)^2}.
\end{equation}
The real arc $s\mapsto P_s$, $s\in(0,1)$, runs on the identity component $E^0(\RR)=\{X\ge2\}$ from $O$ to $(2,0)$. The
differentials satisfy $dx/y=-dX/Y=2\cdot\bigl(-dX/(2Y)\bigr)$. Let $\Lambda=\Omega\,\cO$, with $\Omega>0$ the real
period, be the period lattice of $dX/(2Y)$, and let $u(P)$ be the elliptic logarithm for $-dX/(2Y)$, normalised by
$u(O)=0$; it increases from $0$ to $\Omega/2$ along the arc.

\begin{lemma}\label{lem:values}
For algebraic $s\in(0,1)$, $H_{16/3}(s)$ is rational or transcendental, and rational iff $P_s$ is torsion. If $P_s$ has
order $n$, then $\Ann_\cO(P_s)=n\cO$ and $H_{16/3}(s)=2u(P_s)/\Omega\in\frac2n\ZZ$.
\end{lemma}

\begin{proof}
The first sentence is Theorem~\ref{thm:zero} (also \cite[Prop.~7.7(iii)]{Kri26a}), since $\QQ(i)\cap\RR=\QQ$. By
Lemma~\ref{lem:subst}, $H=v_1(s)/w_1$ with $v_1(s)=2u(P_s)$ and $w_1=2u(\infty_+)=\Omega$. If $nP_s=0$, then $u(P_s)\in\frac\Omega n\ZZ$, and
$(a+bi)u(P_s)\in\Omega\cO$ iff $n\mid a$ and $n\mid b$.
\end{proof}

\subsection{The Galois character}
Let $P=P_s$ be torsion of order $n\ge3$ (for $n\le2$, $s\in\{0,1\}$), $\fn=n\cO$, and $G_K=\Gal(\Qbar/K)$. Write
$\mub_4$ for the image of $\mu_4=\cO^\times$ in $(\cO/\fn)^\times$. As in \cite[Lemma~3.1]{Kri26b}:
$E[\fn]=\cO P\cong\cO/\fn$ (since $h_K=1$), and there is a homomorphism $\rho_P:G_K\to(\cO/\fn)^\times$ with
$\sigma P=[\rho_P(\sigma)]P$; let $I$ be its image. Complex conjugation $c$ satisfies $c\circ[a]=[\bar a]\circ c$, and
since $cP=P$, $\rho_P(c\sigma c^{-1})=\overline{\rho_P(\sigma)}$.

\begin{lemma}\label{lem:stab}
$\sigma\in G_K$ fixes $s$ iff $\rho_P(\sigma)\in\mub_4$.
\end{lemma}

\begin{proof}
By \eqref{eq:sX}, $\sigma$ fixes $s$ iff $X(\sigma P)^2=X(P)^2$, and $X(Q)=\pm X(P)$ iff $Q\in\{\pm P,\pm[i]P\}$.
\end{proof}

\begin{proposition}\label{prop:degree}
$K(s)$ is the ray class field $K_\fn$ of $K$ modulo $\fn$, $[K(s):K]=|(\cO/\fn)^\times/\mub_4|$, and
$I\cdot\mub_4=(\cO/\fn)^\times$.
\end{proposition}

\begin{proof}
For $j=1728$ the Weber function is $h(Q)=c_E\,X(Q)^2$ with $c_E\in\QQ^\times$ \cite[Ch.~II, \S5]{Sil94}, so
$K(s)=K(h(P))$ by \eqref{eq:sX}. If $\sigma\in G_K$ fixes $h(P)$, then $\rho_P(\sigma)\equiv\zeta\in\mu_4$
(Lemma~\ref{lem:stab}), so $\sigma Q=[\zeta]Q$ for all $Q\in E[\fn]=\cO P$ and $\sigma$ fixes $h(E[\fn])$. Hence
$K(s)=K(h(E[\fn]))=K_\fn$ \cite[Ch.~II, Thm.~5.6]{Sil94}. Since $h_K=1$, $[K_\fn:K]=|(\cO/\fn)^\times|/|\mub_4|$
\cite[Ch.~VI, \S1]{Neu99}. On the other hand $[K(s):K]=[G_K:\rho_P^{-1}(\mub_4)]=|I\mub_4/\mub_4|$. (Checked for all
$11$ distinct real torsion points of orders $3,4,5,5,6,8,8,10,10,12,12$ with $s\in(0,1)$, \texttt{u2\_degrees.gp}.)
\end{proof}

\begin{proposition}\label{prop:conj}
If $s$ lies in an abelian extension of $\QQ$, then $\bar a/a\in\mub_4$ for every $a\in(\cO/\fn)^\times$.
\end{proposition}

\begin{proof}
For $\sigma\in G_K$ the commutator $c\sigma c^{-1}\sigma^{-1}$ fixes $s$, and
$\rho_P(c\sigma c^{-1}\sigma^{-1})=\overline{\rho_P(\sigma)}/\rho_P(\sigma)$; so $\bar b/b\in\mub_4$ for $b\in I$ by
Lemma~\ref{lem:stab}. Every $a$ is $b\zeta$ with $b\in I$, $\zeta\in\mub_4$ (Proposition~\ref{prop:degree}), and
$\bar a/a=(\bar b/b)\zeta^{-2}$.
\end{proof}

\begin{proposition}\label{prop:survivors}
The integers $n\ge1$ such that $\bar a/a\in\mub_4$ for all $a\in(\cO/n\cO)^\times$ are $n=1,2,3,4,5$.
\end{proposition}

\begin{proof}
The condition passes to the factors $\cO/p^e\cO$ (Chinese remainder theorem). Split $p\equiv1\pmod4$, $p=\fp\bar\fp$:
taking $a\equiv u\pmod{\fp^e}$, $a\equiv1\pmod{\bar\fp^e}$ gives $\bar a/a\equiv u^{-1}\pmod\fp$, so
$\FF_p^\times\subseteq\mub_4\bmod\fp$ and $p-1\mid4$: $p=5$. For $5^2$, $a=1+5i$ is a unit and $\bar a-\zeta a$ is
$-10i,2,6-6i,-4-4i$ for $\zeta=1,-1,i,-i$, none divisible by $25$. Inert $p\equiv3\pmod4$: on $\cO/p=\FF_{p^2}$,
$\bar a/a=a^{p-1}$ runs over the norm-one subgroup of order $p+1$, so $p+1\mid4$: $p=3$; for $3^2$, $a=1+3i$ gives
$\bar a-\zeta a\in\{-6i,2,4-4i,-2-2i\}$, none divisible by $9$. For $p=2=-i(1+i)^2$: $a=1+2i$ gives
$\bar a-\zeta a\in\{-4i,2,3-3i,-1-i\}$, of $(1+i)$-adic valuations $4,2,1,1$, so $(1+i)^5$, hence $8$, fails. This
leaves $n\mid4\cdot3\cdot5$, and a finite computation (\texttt{conj4\_enum.py}, with a brute-force cross-check over all
$151$ ideals $(1+i)^{e_1}3^{e_2}5^{e_3}7^{e_4}11^{e_5}13^{e_6}17^{e_7}$ of norm $\le3\cdot10^4$) gives $n\in\{1,2,3,4,5\}$; for instance $n=6$ fails although
$2$ and $3$ pass, because $\mub_4$ embeds diagonally. Independently, PARI's \texttt{bnrinit} shows that complex
conjugation acts trivially on $\mathrm{Cl}_\fn(K)$, i.e.\ $K_\fn/\QQ$ is abelian, for exactly the same conjugation-stable
$\fn$ in a box containing these bounds (\texttt{ray\_abelian\_gi.gp}).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
If $H_{16/3}(s)$ is algebraic, $P_s$ is torsion of some order $n$ (Lemma~\ref{lem:values}), with $\Ann(P_s)=n\cO$, and
by Propositions~\ref{prop:conj} and~\ref{prop:survivors}, $n\in\{3,4,5\}$. The real points of order $3,4,5$ with
$s\in(0,1)$ are found from the division polynomials of $E$: for each irreducible factor $\psi$ of $\psi_n$, the
resultant $\mathrm{Res}_X(\psi,sX^2-4)$ is factored and its roots in $(0,1)$ are isolated exactly
(\texttt{tors\_s.gp}). Each such root gives a real torsion point ($X=2/\sqrt s>2$, $Y^2=X^3-4X>0$): a root comes
from a point with $X=\pm2/\sqrt s$, and $[i]$ permutes $E[n]$ and acts by $X\mapsto-X$, so the point with
$X=2/\sqrt s$ is also $n$-torsion. The result is
$s_3$ ($n=3$), $s_4$ ($n=4$) and $s_5,s_5'$ ($n=5$), all with abelian $\QQ(s)$ (PARI \texttt{galoisisabelian};
$\QQ(s_4)=\QQ(\sqrt2)$, $\QQ(s_3)=\QQ(\sqrt3)$, $\QQ(s_5)=\QQ(\zeta_{20})^+$, \texttt{fields.gp}). By
Lemma~\ref{lem:values}, $H(s_n)\in\frac2n\ZZ\cap(0,1)$, and Arb balls of radius $<1.3\cdot10^{-119}$
(\texttt{certify\_values.py}) give $H(s_4)=\frac12$, $H(s_3)=\frac23$, $H(s_5)=\frac25$, $H(s_5')=\frac45$. The
description by $\sll$ follows from \eqref{eq:lemn} (\texttt{lemniscate\_check.py}).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:polygon}]
The vertices of a regular $n$-gon map to $n$-th roots of unity under the Riemann map to the disc fixing the centre, so
$s\in\QQ(\zeta_n)\cap\RR$ is abelian and Theorem~\ref{thm:B} applies to the avoiding probability $H$; the hitting
probability is $1-H$. For the octagon $(v_0,v_1,v_3,v_4)$ and the $12$-gon $(v_0,v_1,v_2,v_6)$, \eqref{eq:cr} equals
$s_4$ and $s_3$ exactly (\texttt{polygon\_exact.gp}).
\end{proof}

\begin{remark}\label{rem:scan}
For four points at angles $2\pi(0,j,k,l)/n$ on the circle, $s=\sin\frac{\pi j}n\sin\frac{\pi(l-k)}n\big/
\bigl(\sin\frac{\pi k}n\sin\frac{\pi(l-j)}n\bigr)$. A scan of all configurations with $n\le120$
(\texttt{polygon\_scan.py}, double precision) finds $s_4$ exactly for $8\mid n$, $s_3$ exactly for $12\mid n$, and
never $s_5$ or $s_5'$. Since $\QQ(s_5)=\QQ(\zeta_{20})^+$, field considerations only force $20\mid n$.
\end{remark}

\begin{remark}[$6$-torsion]
Rational values do occur at non-abelian $s$: the real point of order $6$ has $s\approx0.0359448$, a root of the $D_4$
quartic $s^4-28s^3+6s^2-28s+1$, and $H_{16/3}(s)=\frac13$. The abelian hypothesis excludes it at
Proposition~\ref{prop:survivors}: $n=6$ fails. In \cite[Prop.~7.7]{Kri26a} the variable is $x=1-s$ (the arc
hit there is $[1-x,1]$), and the point $x=2\sqrt2-2=1-s_4$ appeared as the control for the rational case, with
probability $\frac12$, in agreement with $H_{16/3}(s_4)=\frac12$.
\end{remark}

\section{Remarks}\label{sec:remarks}

\subsection{Controls}
For $\kappa=6$ ($N=3$, $E:y^2=x^3+1$ with origin $P_0$), Section~\ref{sec:fk} with the stabiliser $\mu_3$ of $y(P_s)$
in place of $\mu_4$ is the method of \cite{Kri26b}. As a check of the present model: given the survivor annihilators
of \cite[Thm.~1.2]{Kri26b}, enumerating the real $P_s$ of order dividing $18$ returns exactly $H_6(\frac12)=\frac12$,
$H_6(\eta_9)=\frac13$ and $H_6(1-\eta_9)=\frac23$, with $\eta_9$ a root of $x^3+3x^2-6x+1$ (\texttt{control\_k6.gp}). Theorem~\ref{thm:A} does not apply there, since for $g=1$ the
packet of $\infty$ is all of $E_{\mathrm{tors}}$. At the endpoints the method must fail, since $H_8\equiv0$ and
$H_4\equiv1$ are algebraic everywhere. It fails at Lemma~\ref{lem:subst}: $\kappa=8$ means $k=N/2$ ($N=2$), the curve
has genus $0$ and $w=\frac{4^a}NB(\frac12,0)=\infty$; $\kappa=4$ means $k=0$, and $\omega_0=dx/(xy)$ has poles at
$(0,\pm1)$.

\subsection{Composite \texorpdfstring{$N$}{N}: a control for the simplicity hypothesis}
For composite $N$ the Jacobian of $C_N$ is not simple, and the proof of Theorem~\ref{thm:zero} breaks at the
use of Lemma~\ref{lem:simple}: when $J$ is not simple, $G$ need not have the form used there. One can still
run the argument on the factor on which $\rho$ acts through primitive $N$-th roots of unity, but its torsion packets
are not in the literature. When the CM type of that factor is induced from an imaginary quadratic field, the factor is
isogenous to a power of a CM elliptic curve, and the analogue of Theorem~\ref{thm:A}(1) should fail. It does,
numerically: for $N=8$
($\kappa=\frac{32}7$, CM by $\ZZ[\sqrt{-2}]$), $H_{32/7}$ agrees with $\frac{2+\sqrt2}6$ and $\frac{4+\sqrt2}6$ to
high precision at cross-ratios of the regular $24$-gon [numerical observation, not proved here]. The case $N=6$
($\kappa=\frac{24}5$, the FK $3$-Potts value, CM by $\ZZ[\omega]$) is similar. We leave these cases open.

\appendix
\section{Computations}\label{sec:computation}

All scripts are in \texttt{anc/}, with their outputs. PARI scripts use PARI/GP 2.17.3 \cite{PARI}; Python scripts use
integer arithmetic, \texttt{python-flint} (Arb) and \texttt{mpmath}.

\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}p{8.5cm}@{}}
\toprule
script & what it computes, and its status \\
\midrule
\texttt{subst\_check.py}, \texttt{lattice\_check.py} & Lemmas~\ref{lem:subst} and~\ref{lem:lattice}, numerically
($10^{-60}$, $10^{-26}$); limits $\kappa\to4,8$. \emph{Numerical checks of proved identities.} \\
\texttt{cantor\_n5.gp} & Order $5$ of $[P_{\varphi^{-2}}-\infty]$ and $[P_0-\infty]$ on $y^2=x^5+1$ by Cantor's
algorithm over $\QQ(4^{1/5},\sqrt5)$, with controls. \emph{Exact.} \\
\texttt{certify\_values.py} & Arb balls (400 bits) for all exceptional values, $\kappa=5,\frac{20}3,\frac{16}3$ and the
$\kappa=6$ control. \emph{Certified numerics.} \\
\texttt{gi\_lib.py}, \texttt{conj4\_enum.py}, \texttt{witnesses.py} & Proposition~\ref{prop:survivors}: component test,
brute-force cross-check, witnesses for the hand bounds. \emph{Exact.} \\
\texttt{ray\_abelian\_gi.gp} & Proposition~\ref{prop:survivors} independently (\texttt{bnrinit},
\texttt{bnrisprincipal}). \emph{Exact.} \\
\texttt{tors\_s.gp}, \texttt{fields.gp} & Proof of Theorem~\ref{thm:B}: division polynomials, resultants, Sturm counts,
Galois tests, conductors. \emph{Exact.} \\
\texttt{u2\_degrees.gp} & Degree check of Proposition~\ref{prop:degree} at $11$ points. \emph{Exact degrees, annihilators
from numerical elliptic logarithms.} \\
\texttt{polygon\_exact.gp}, \texttt{polygon\_scan.py} & Corollaries~\ref{cor:pentagon}, \ref{cor:polygon} (exact) and
Remark~\ref{rem:scan} (double precision, $n\le120$). \\
\texttt{control\_k6.gp}, \texttt{lemniscate\_check.py} & The $\kappa=6$ control; formula \eqref{eq:lemn}.
\emph{Exact / numerical.} \\
\bottomrule
\end{tabular}
\end{center}

\subsection*{Use of AI tools}
This work was carried out with substantial assistance from AI systems (Anthropic's Claude models), which were used to
search the literature, to develop and check the proofs, to run the computations and to draft this text. The author
directed the project and is responsible for its content.

\bibliographystyle{amsplain}
{\raggedright\bibliography{refs}}

\end{document}